%% file: frequency.tex
\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor,tikz}
\definecolor{ink}{HTML}{194560}
\definecolor{bluecurve}{HTML}{095A76}
\definecolor{redpoint}{HTML}{A64325}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={How often do early blocks of the Möbius function recur?},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\pr}{\mathbb P}
\newcommand{\cB}{\mathcal B}
\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\card}[1]{\lvert#1\rvert}
\newcommand{\ind}{\mathbf 1}
\newcommand{\rfr}{r\text{-free}}

\newcommand{\Nn}{N(n)}
\begin{document}
\begin{center}
{\LARGE\bfseries How often do early blocks\\[3pt]
of the M\"obius function recur?\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $d(a,n)$ be the natural frequency of the word
$\mu(a+1),\ldots,\mu(a+n)$ in the M\"obius sequence.
For $0<\varepsilon<1/10$ we prove, uniformly for
$0\le a\le n^{11/10-\varepsilon}$,
\[
 -\log d(a,n)=\frac{6\log 2}{\pi^2}\,n+A(a/n)\sqrt n+o(\sqrt n).
\]
The continuous function $A$ has its unique minimum $1+1/\sqrt2$
at zero and its unique maximum $2.19173464089939\ldots$ at $15/4$.
Thus the rarest words in this range start at $(15/4+o(1))n$.
The limit at infinity is $2.182110138512359\ldots$, the
coefficient for almost every trajectory of the limiting process.

The term in $\sqrt n$ is the cost of prescribing the exact
squarefree pattern. We obtain it by comparing the cost of a
residue class with the cost of specifying the sites it removes.
To bound the savings from other coverings, we count points
on conics and on elliptic curves with rational $2$-torsion.
Only the passage to signs uses Vojdanovski's theorem on Chowla
correlations. We also treat higher prime powers and determine
the leading term of block entropy for a class of random sieves, with a
stretched exponential bound for deviations of the information.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.29em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\input{question}
\input{price}
\input{cover}
\input{squares}
\input{powers}
\input{signs}
\input{typical}
\input{limit}
\input{extrema}
\input{tail}
\input{constant}

\input{references}
\end{document}

%% file: question.tex
\section{The prefix and its translates}\label{sec:question}

Fix a length $n$. Write down the first $n$ values of the
M\"obius function, then copy out another block of the same
length starting near $15n/4$. Both words recur with positive
natural frequency. The first is more frequent than the second by a factor
\[
  \exp\big((0.4846278597\ldots+o(1))\sqrt n\big).
\]
The second starting point is chosen to make this discrepancy
as large as possible in a growing range. Why should it matter
that one of the words starts at the beginning of the sequence?

For a sequence $z$ on the positive integers put
$z[a,n]=(z(a+j))_{1\le j\le n}$. For integers $a\ge0$ and $n\ge1$ let
\[
 d(a,n)=\lim_{Y\to\infty}\frac1Y
   \#\{0\le b<Y:\mu[b,n]=\mu[a,n]\}.
\]
Write $s(a,n)$ for the same frequency with $\mu^2$ in place of
$\mu$. This records every zero and every nonzero site.
We take the frequency at fixed $a,n$ before letting $n$ grow.
We make no estimate for the first return of a word.
All logarithms are natural.

\begin{thm}\label{th:main}
Let $R(y)=\sum_{1\le m\le y}\mu^2(m)$, $\rho=6/\pi^2$ and
\begin{equation}\label{eq:A}
 A(T)=\int_0^\infty
 \min\{2,R((T+1)x)-R(Tx)\}\,\frac{\dd x}{2x^{3/2}}
 \qquad (T\ge0).
\end{equation}
For each fixed $0<\varepsilon<1/10$, uniformly for
$0\le a\le n^{11/10-\varepsilon}$,
\begin{align}
 -\log s(a,n)&=A(a/n)\sqrt n+o(\sqrt n),\label{eq:free}\\
 -\log d(a,n)&=\rho n\log 2+A(a/n)\sqrt n+o(\sqrt n).\label{eq:mu}
\end{align}
The function $A$ is continuous. It has a unique minimum at $0$
and a unique maximum at $15/4$, with
\[
 A(0)=1+1/\sqrt2,\qquad
 2.1917346408993918<A(15/4)<2.1917346408993919 .
\]
For all $T\ge2$ and every $\eta>0$,
\begin{equation}\label{eq:typ}
 A(T)=c_*+O_\eta(T^{-1/3+\eta}),\qquad
 2.1821101385123590<c_*<2.1821101385123592 .
\end{equation}
\end{thm}

The error in~\eqref{eq:typ} describes the function $A$.
We claim no such rate for the remainders in
\eqref{eq:free} and~\eqref{eq:mu}. The exponent $11/10$ is
a sufficient range for our argument.

\begin{cor}\label{cor:extreme}
Take either frequency in Theorem~\ref{th:main}, with the same
range of $a$. A sequence of starts $a=a_n$ attains the largest
frequency up to a factor $\exp(o(\sqrt n))$ if and only if
$a/n\to0$. For the smallest frequency the condition is
$a/n\to15/4$.
\end{cor}

\begin{proof}
The limit at infinity is strictly between the two extreme
values. On any closed subset of $[0,\infty)$ avoiding
one of the two extrema there is therefore a positive gap
from its value. Use uniformity and take the test starts
$0$ and $\lfloor15n/4\rfloor$.
\end{proof}

\input{figure}

\subsect{A typical word}
Choose one independent uniform forbidden class modulo
each prime square, and let $S_n$ be the set of sites in
$[1,n]$ avoiding all these classes. Write $p_n$ for its
law, so that $p_n(S_n)$ is the mass of the set actually
drawn. This is the Mirsky measure on blocks. With the
same classes for every $n$,
\begin{equation}\label{eq:typical-first}
 \frac{-\log p_n(S_n)}{\sqrt n}\longrightarrow c_*
 \qquad\text{almost surely and in }L^1 .
\end{equation}
In particular the Shannon entropy of $S_n$ is
$(c_*+o(1))\sqrt n$. Give its sites independent fair signs
and use zero elsewhere. This yields the limiting block
laws of $\mu$ by Vojdanovski's theorem \cite{V}. For this
process the information of the observed word is almost surely
$\rho n\log 2+(c_*+o(1))\sqrt n$. Thus the arithmetic
prefix has an atypical information cost even though it
belongs to a sequence realizing all these limiting frequencies.

\subsect{Earlier work}
Mirsky \cite{Mir} calculated densities for power-free
patterns. Pleasants and Huck \cite[Theorems~1--4]{PH}
gave formulas for exact patches, characterized positive
frequency and proved zero measure entropy for power-free
lattice points. In particular their proof separates the
patches requiring many individual exclusions from those
specified by small moduli and few further deletions.
We make this choice separately for each modulus and prove
a matching lower bound on information. The normalization by $n$ in the entropy rate conceals
the term of order $\sqrt n$ in~\eqref{eq:typical-first}.

For general coprime moduli the product model, genericity
and the interpretation of Chowla in terms of an independent
choice of signs are developed by El Abdalaoui, Lema\'nczyk
and de la Rue \cite[Proposition~2.4 and Theorems~4.1, 6.1]{ELR}.
The case of the M\"obius function now follows unconditionally
from \cite{V}.

Gorodetsky, Mangerel and Rodgers \cite{GMR} studied the
number of surviving sites and its fluctuations. We use
their moment estimates when passing to signed typical
words. Our earlier estimate for arbitrary ternary words
\cite[Section~10]{Sieve} determines the frequency to within
$\exp(o(n))$ when the support is admissible. For the words
considered here the correction in~\eqref{eq:mu} falls
entirely within that error. It depends on the arrangement
of the zeros.

\subsect{How the proof divides}
Section~\ref{sec:price} explains the truncation at two
in~\eqref{eq:A}. Section~\ref{sec:cover} reduces the arithmetic
estimate to bounds for coincidences of two or three deleted
sites. Sections~\ref{sec:squares} and~\ref{sec:powers} prove
these bounds. Section~\ref{sec:signs} recovers the signs.
For the typical block, Section~\ref{sec:typical} recovers
information on a forbidden class by listing its possible
values after all deletions. Section~\ref{sec:limit} connects
this information to the limit of the arithmetic profile.
The final three sections locate the extrema and bound $c_*$.

%% file: figure.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,line join=round,line cap=round]
\begin{scope}[xshift=0.000cm]
\draw[black!16] (0,0.0690) node[left,black] {$1.7$} -- (5.92,0.0690);
\draw[black!16] (0,0.7589) node[left,black] {$1.8$} -- (5.92,0.7589);
\draw[black!16] (0,1.4488) node[left,black] {$1.9$} -- (5.92,1.4488);
\draw[black!16] (0,2.1388) node[left,black] {$2.0$} -- (5.92,2.1388);
\draw[black!16] (0,2.8287) node[left,black] {$2.1$} -- (5.92,2.8287);
\draw[black!16] (0,3.5186) node[left,black] {$2.2$} -- (5.92,3.5186);
\draw[black!60] (0,3.56) -- (0,0) -- (5.92,0);
\draw[black!60] (0.0000,0) -- ++(0,-.07) node[below,black] {$0$};
\draw[black!60] (1.4800,0) -- ++(0,-.07) node[below,black] {$1$};
\draw[black!60] (2.9600,0) -- ++(0,-.07) node[below,black] {$2$};
\draw[black!60] (4.4400,0) -- ++(0,-.07) node[below,black] {$3$};
\draw[black!60] (5.9200,0) -- ++(0,-.07) node[below,black] {$4$};
\node[anchor=west] at (5.99,0) {$T$};
\draw[black!66,dashed] (0,3.3952) -- (5.92,3.3952);
\draw[bluecurve,line width=.93pt] plot coordinates {
(0.0000,0.1180)(0.0493,0.3127)(0.0987,0.5043)(0.1480,0.6929)(0.1973,0.8786)(0.2467,1.0617)
(0.2960,1.2421)(0.3453,1.4201)(0.3947,1.5957)(0.4440,1.7690)(0.4933,1.9400)(0.5427,2.1090)
(0.5920,2.2759)(0.6413,2.4408)(0.6907,2.6038)(0.7400,2.7650)(0.7893,2.8183)(0.8387,2.8742)
(0.8880,2.9324)(0.9373,2.9926)(0.9867,3.0545)(1.0360,3.0591)(1.0853,3.0669)(1.1347,3.0777)
(1.1840,3.0911)(1.2333,3.1069)(1.2827,3.1250)(1.3320,3.1450)(1.3813,3.1668)(1.4307,3.1904)
(1.4800,3.2154)(1.5293,3.2092)(1.5787,3.2050)(1.6280,3.2027)(1.6773,3.2023)(1.7267,3.2036)
(1.7760,3.2064)(1.8253,3.2108)(1.8747,3.2165)(1.9240,3.2236)(1.9733,3.2319)(2.0227,3.2413)
(2.0720,3.2518)(2.1213,3.2634)(2.1707,3.2759)(2.2200,3.2893)(2.2693,3.2884)(2.3187,3.2886)
(2.3680,3.2898)(2.4173,3.2920)(2.4667,3.2950)(2.5160,3.2990)(2.5653,3.3038)(2.5900,3.3065)
(2.6147,3.3034)(2.6640,3.2980)(2.7133,3.2935)(2.7627,3.2899)(2.8120,3.2870)(2.8613,3.2850)
(2.9107,3.2837)(2.9600,3.2831)(3.0093,3.2833)(3.0587,3.2841)(3.1080,3.2855)(3.1573,3.2876)
(3.2067,3.2902)(3.2560,3.2934)(3.3053,3.2972)(3.3547,3.3015)(3.4040,3.3063)(3.4533,3.3115)
(3.5027,3.3173)(3.5520,3.3235)(3.6013,3.3301)(3.6507,3.3372)(3.7000,3.3446)(3.7493,3.3432)
(3.7987,3.3423)(3.8480,3.3418)(3.8973,3.3418)(3.9467,3.3422)(3.9960,3.3431)(4.0453,3.3443)
(4.0947,3.3459)(4.1440,3.3480)(4.1933,3.3504)(4.2427,3.3531)(4.2920,3.3562)(4.3413,3.3596)
(4.3907,3.3634)(4.4400,3.3675)(4.4893,3.3718)(4.5387,3.3765)(4.5880,3.3815)(4.6373,3.3867)
(4.6867,3.3922)(4.7360,3.3980)(4.7853,3.4041)(4.8347,3.4104)(4.8840,3.4169)(4.9333,3.4237)
(4.9827,3.4261)(5.0320,3.4288)(5.0813,3.4317)(5.1307,3.4349)(5.1800,3.4383)(5.2293,3.4420)
(5.2787,3.4459)(5.3280,3.4500)(5.3773,3.4543)(5.4267,3.4589)(5.4760,3.4598)(5.5253,3.4609)
(5.5500,3.4616)(5.5747,3.4607)(5.6240,3.4591)(5.6733,3.4577)(5.7227,3.4540)(5.7720,3.4506)
(5.8213,3.4474)(5.8707,3.4445)(5.9200,3.4418)};
\fill[redpoint] (0,0.1180) circle (1.85pt);
\end{scope}
\begin{scope}[xshift=7.400cm]
\draw[black!16] (0,0.7120) node[left,black] {$2.17$} -- (5.92,0.7120);
\draw[black!16] (0,1.8987) node[left,black] {$2.18$} -- (5.92,1.8987);
\draw[black!16] (0,3.0853) node[left,black] {$2.19$} -- (5.92,3.0853);
\draw[black!60] (0,3.56) -- (0,0) -- (5.92,0);
\draw[black!60] (0.0000,0) -- ++(0,-.07) node[below,black] {$2$};
\draw[black!60] (1.4800,0) -- ++(0,-.07) node[below,black] {$4$};
\draw[black!60] (2.9600,0) -- ++(0,-.07) node[below,black] {$6$};
\draw[black!60] (4.4400,0) -- ++(0,-.07) node[below,black] {$8$};
\draw[black!60] (5.9200,0) -- ++(0,-.07) node[below,black] {$10$};
\node[anchor=west] at (5.99,0) {$T$};
\draw[black!66,dashed] (0,2.1491) -- (5.92,2.1491);
\draw[bluecurve,line width=.93pt] plot coordinates {
(0.0000,0.2221)(0.0493,0.2382)(0.0987,0.2984)(0.1480,0.3992)(0.1973,0.5375)(0.2467,0.7106)
(0.2960,0.9159)(0.3453,1.1510)(0.3700,1.2791)(0.3947,1.2550)(0.4440,1.2312)(0.4933,1.2382)
(0.5427,1.2741)(0.5920,1.3371)(0.6413,1.4254)(0.6907,1.5376)(0.7400,1.6723)(0.7893,1.8280)
(0.8387,2.0037)(0.8880,2.1981)(0.9373,2.4101)(0.9867,2.6389)(1.0360,2.7267)(1.0853,2.8321)
(1.1347,2.9542)(1.1840,3.0921)(1.2333,3.2451)(1.2827,3.2800)(1.2950,3.2912)(1.3320,3.2477)
(1.3567,3.2240)(1.3813,3.1609)(1.4307,3.0476)(1.4800,2.9508)(1.5293,2.8697)(1.5787,2.8037)
(1.6280,2.7522)(1.6650,2.7226)(1.6773,2.6924)(1.7267,2.5802)(1.7760,2.4820)(1.8253,2.3972)
(1.8747,2.3253)(1.9240,2.2657)(1.9733,2.2180)(2.0227,2.0959)(2.0720,1.9859)(2.1213,1.8876)
(2.1707,1.8005)(2.2200,1.7242)(2.2693,1.6584)(2.3187,1.6026)(2.3680,1.5566)(2.4173,1.5200)
(2.4667,1.4924)(2.5160,1.4736)(2.5653,1.4633)(2.5900,1.4612)(2.6147,1.4335)(2.6640,1.3846)
(2.7133,1.3439)(2.7627,1.3112)(2.8120,1.2863)(2.8613,1.2688)(2.9107,1.2586)(2.9600,1.2555)
(3.0093,1.2591)(3.0587,1.2694)(3.1080,1.2861)(3.1573,1.3091)(3.2067,1.3380)(3.2560,1.3239)
(3.3053,1.3160)(3.3300,1.3143)(3.3547,1.2652)(3.4040,1.1721)(3.4533,1.0855)(3.5027,1.0053)
(3.5520,0.9313)(3.6013,0.8634)(3.6507,0.8013)(3.7000,0.7450)(3.7493,0.6943)(3.7987,0.6490)
(3.8480,0.6091)(3.8973,0.5743)(3.9467,0.5445)(3.9960,0.5197)(4.0453,0.4996)(4.0947,0.4842)
(4.1440,0.4734)(4.1933,0.4670)(4.2427,0.4649)(4.2920,0.4671)(4.3167,0.4698)(4.3413,0.4618)
(4.3907,0.4490)(4.4400,0.4403)(4.4893,0.4356)(4.5387,0.4349)(4.5880,0.4380)(4.6373,0.4449)
(4.6867,0.4554)(4.7360,0.4695)(4.7853,0.4871)(4.8347,0.5081)(4.8840,0.5325)(4.9333,0.5601)
(4.9827,0.5909)(5.0320,0.6249)(5.0813,0.6619)(5.1307,0.7020)(5.1800,0.7449)(5.2293,0.7908)
(5.2787,0.8394)(5.3280,0.8908)(5.3773,0.9260)(5.4267,0.9641)(5.4760,1.0048)(5.5253,1.0482)
(5.5747,1.0942)(5.6240,1.1427)(5.6733,1.1937)(5.7227,1.2471)(5.7720,1.3030)(5.8213,1.3611)
(5.8707,1.4216)(5.9200,1.4843)};
\draw[redpoint,densely dotted] (1.2950,3.2912) -- (1.2950,.57) node[below,fill=white] {$15/4$};
\fill[redpoint] (1.2950,3.2912) circle (1.85pt);
\end{scope}
\end{tikzpicture}
\caption{The coefficient $A(T)$ on $[0,4]$ and with an expanded
vertical scale on $[2,10]$. The dashed line is the typical value $c_*$.
The curves are sampled from the gap formula~\eqref{eq:gaps},
including its breakpoints.}\label{fig:profile}
\end{figure}

%% file: price.tex
\section{The cost of a prime power}\label{sec:price}

A positive integer is $r$-free if no $p^r$ divides it, where
$r\ge2$ is a fixed integer and $p$ runs through the primes.
Write $R_r(y)$ for the number of such integers up to $y$,
$\rho_r=1/\zeta(r)$, and
\[
 z_r(j)=\lambda(j)\ind_{\{j\ \rfr\}},\qquad
 \lambda(j)=(-1)^{\Omega(j)} ,
\]
where prime factors are counted with multiplicity in $\Omega$.
Denote the block frequencies for $z_r^2$ and $z_r$ by
$s_r(a,n)$ and $d_r(a,n)$ respectively. Thus $s_2=s$ and $d_2=d$.

\subsect{An exact model for the support}
For each $p$ choose an independent uniform residue modulo $p^r$
and remove its class from $(a,a+n]$. The probability that the
remaining sites are exactly the $r$-free integers in this interval
is $s_r(a,n)$. Indeed up to any fixed cutoff this follows by the
Chinese remainder theorem applied to translates of the interval.
At a fixed site $j$ of a translate with start $b$, we test
$b+j$ in place of $a+j$. For $0\le b<Y$ the number of
occurrences there of multiples of omitted prime powers is at
most $(Y+n)\sum_{\rm omitted}p^{-r}$. This also
justifies passage to all primes as $Y\to\infty$ at fixed $n$.
The probability is positive. One can prescribe zero for all
primes with $p^r\le a+n$ and require every remaining class
to miss the interval.

\subsect{One site or a class?}
Consider first $a=0$, $r=2$ and $n/2<p^2\le n$.
The class $0\bmod p^2$ removes just $p^2$. To reproduce the
pattern, some class has to remove this site. Requiring
$p^2$ itself to do so costs $\log n+O(1)$ in negative log
probability. There is a cheaper option for the whole list
of such sites.

Say there are $m$ of them. Fix $m$ larger prime squares between
$2n$ and $Cn$, where $C$ is a sufficiently large constant.
Each of the $m!$ assignments of these squares to the sites gives
a disjoint event with probability at least $(Cn)^{-m}$.
Since $m\asymp\sqrt n/\log n$, the cost per site is at most
\[
             \log(Cn)-\frac{\log m!}{m}
              =\left(\frac12+o(1)\right)\log n .
\]
The permutation argument occurs already in Grimmett
\cite[(A.6)]{Grim}. For coverings that also preserve a
specified set of sites see Cellarosi \cite[Proposition~4.4]{Cell}.
Jiang \cite[Sections~3--4]{Jiang} sums over injections to
estimate the frequency of long runs without $r$-free integers.

The original classes can be made harmless. For example, once
multiples of four and nine have been removed, choose a representative
$v\in[1,p^2]$ satisfying $4\mid v$ and $9\mid v+p^2$.
A fixed positive fraction of the choices work. Every occurrence of this
class in the interval is one of these two sites.
For $n/3<p^2\le n/2$ both $p^2$ and $2p^2$
need to be removed. Naming the class now costs as little to
leading order as specifying two individual sites.

For general $r$ set
\[
 \alpha=1/r,\quad X=n^\alpha,\quad \Nn=\pi(X),\quad
 T=a/n,\qquad f(m)=\min(1,(1-\alpha)m).
\]
Here $\pi$ counts primes. There are $n^{\alpha+o(1)}$
available moduli on the scale of $n$, which changes the cost
per individual site to $(1-\alpha)\log n$.
The function $f$ selects the smaller of the two costs in units
of $\log n$. For a prime power of size $s n$ the multiples in
the window have indices in $(T/s,(T+1)/s]$. An index which
is itself divisible by a small prime power costs nothing.
Thus the expected expression for the total cost is a sum of
$f$ applied to the number of $r$-free indices.

\begin{thm}\label{th:all}
Let
\[
 \kappa_2=\tfrac15,\qquad \kappa_r=\frac{1}{r+1}\quad(r\ge3),
 \qquad
 F_r(T)=\int_0^\infty
 f\big(R_r((T+1)x)-R_r(Tx)\big)\alpha x^{-1-\alpha}\dd x .
\]
For every fixed $0<\kappa<\kappa_r$, uniformly for integer
$0\le a\le nX^\kappa$,
\begin{align}
 -\log s_r(a,n)&=(F_r(T)+o(1))\Nn\log n,\label{eq:s}\\
 -\log d_r(a,n)&=\rho_r n\log 2+(rF_r(T)+o(1))X.\label{eq:d}
\end{align}
The function $F_r$ is continuous and
$F_r(0)=1-\alpha+\alpha 2^{-\alpha}$.
\end{thm}

The prime number theorem gives $\Nn\log n\sim rX$.
Since $2F_2=A$, this proves the two frequency assertions
of Theorem~\ref{th:main} once we establish the theorem.
To see the value at zero, observe that $1$ and $2$ are
$r$-free. In the variable $s=1/x$, the integrand apart from
the weight $\alpha s^{\alpha-1}$ takes the successive values
$1,1-\alpha,0$ with breaks at $1/2$ and $1$.

\subsect{Replacing the prime sum by the integral}
Fix $0<e<1$ and $L\ge2$. The part of the $s$-integral
up to $e$ costs at most $e^\alpha$. For $s>L$ sum the
contributions of all possible indices $j$, even those that
fail to be $r$-free. This gives the uniform upper bound
\begin{equation}\label{eq:sumlength}
 \big((T+1)^\alpha-T^\alpha\big)\sum_{1\le j\le(T+1)/L}j^{-\alpha}
 \ll_r L^{\alpha-1}.
\end{equation}
Indeed $j$ can occur only for $T/j<s\le(T+1)/j$.
Continuity follows by dominated convergence on $[e,L]$
and these uniform estimates.

In the rest of the arithmetic proof take $0\le T\le X^\kappa$
as in Theorem~\ref{th:all}. Implicit constants may depend on
$r,\kappa$ and on fixed cutoffs. Put
\[
 m_p=R_r((a+n)/p^r)-R_r(a/p^r),\qquad
 W=\sum_{en<p^r\le Ln} f(m_p).
\]
We have
\begin{equation}\label{eq:prime}
 \frac W{\Nn}
 =\int_e^L f\big(R_r((T+1)/s)-R_r(T/s)\big)
           \alpha s^{\alpha-1}\dd s+o_{e,L}(1).
\end{equation}
In the real variable $p\asymp_{e,L} X$ the summand is constant
on $O_e(1+T)$ intervals. Their endpoints come from indices
$j\le (1+T)/e$. Discarding intervals shorter than $X^{2/3}$
costs $O_e((1+T)X^{2/3})=o(\Nn)$ even counting integers.
On the other intervals the prime count equals the length
divided by $\log X$, up to a uniform factor $1+o(1)$.
Indeed Guth and Maynard \cite[Corollary~1.3]{GM} give this
for lengths in $[Y^{17/30+\delta},Y^{0.99}]$ at left endpoint
$Y\asymp_{e,L}X$, for fixed small $\delta>0$. Subdivide longer
intervals into pieces of size comparable to $Y^{9/10}$.
Now use $p=X s^\alpha$.

The number of primes with $p^r>Ln$ for which a multiple
lies in the window is
\begin{equation}\label{eq:outer}
                    O_r\big(L^{\alpha-1}\Nn\big).
\end{equation}
For this sum over $j\le (1+T)/L$ the prime counts in
$(X(T/j)^\alpha,X((T+1)/j)^\alpha]$. If the sum is nonempty,
$T\ge L-1\ge1$. The left endpoint $Y$ is at least $X$,
and the length is $\asymp_r Y/T\gg_r Y^{3/4}$.
The same prime estimate gives an upper bound by a constant
times the length divided by $\log X$. Sum the lengths
using~\eqref{eq:sumlength}.

%% file: cover.tex
\section{Producing the pattern and excluding cheaper coverings}\label{sec:cover}

\subsect{An event of sufficiently high probability}
Prescribe the zero class for $p^r\le en$ and for the prime
powers counted in~\eqref{eq:outer}. In the range
$en<p^r\le Ln$, which we call the band, prescribe zero if
$m_p\ge2$. For each remaining prime in the band ask that
every site in its chosen class has already been removed by
the small primes. As in the example above, a fixed positive
proportion of classes work. For the representative
$v\in(a,a+p^r]$, impose
\[
          v+i p^r\equiv0\pmod{\ell_i^r}
          \qquad(0\le i<\lceil 1/e\rceil)
\]
with distinct fixed small primes $\ell_i$. This gives one
progression of fixed modulus for $v$. For large $n$, all the
$\ell_i^r$ are below $en$, and the imposed conditions cover
every occurrence of the class in the window.

A multiple $jp^r$ from the band with $j$ failing to be $r$-free
has already been removed, since $j\le(1+T)/e$.
If $j$ is $r$-free, the only prime $q$ such that $q^r\mid jp^r$
is $p$. In particular the marked multiple determines its prime.
Thus it remains to remove precisely the $m$ distinct sites
corresponding to the $m$ primes with $m_p=1$.
Choose $m$ fixed prime powers in $(Ln,C_L n]$ avoiding those
of~\eqref{eq:outer}. This is possible by the prime number
theorem with $C_L$ large in terms of $r,L$.
As before the assignments give probability at least
$m!/(C_Ln)^m$. Require all other prime powers beyond $Ln$
to miss the window. This last event costs
$O(n\sum_{p^r>Ln}p^{-r})=O_L(\Nn)$ in negative log probability.

For $0\le m\le\pi((Ln)^\alpha)$, Stirling's estimate gives
\[
 m\log(C_Ln)-\log m!\le (1-\alpha)m\log n+o_L(\Nn\log n)
\]
uniformly, since $m\log(\Nn/m)\le \Nn$ with the value zero
at $m=0$. The small primes cost at most
$(e^\alpha+o_e(1))\Nn\log n$. Adding the costs gives
\begin{equation}\label{eq:coverupper}
 -\log s_r(a,n)\le
 \big(W+O_r((e^\alpha+L^{\alpha-1})\Nn)+o_{e,L}(\Nn)\big)\log n .
\end{equation}

\subsect{Sites which any covering must hit}
For each $p$ in the band mark the first two sites $jp^r$
in the window with $j$ $r$-free, or as many as exist if
there are fewer. Give the first weight $1-\alpha$ and the
second weight $\alpha$. The marked sites are distinct and
their total weight is $W$. To reproduce the pattern every one
must be removed.

We separate a prime $q$ used for removal from a prime $p$
used for marking. Choose $\beta>\kappa$ sufficiently close to
$\kappa$ that
\begin{equation}\label{eq:beta}
 \beta<1/3,\qquad
 3\kappa+2\beta<1\quad(r=2),\qquad
 2\kappa+(r-1)\beta<1\quad(r\ge3),
\end{equation}
where only the relevant inequality is required.

If $q\le X^{1/4}$, each nonzero class modulo $q^r$ contains
at least
\[
 \frac{n}{q^r}\left(1-\sum_{d\ge2}d^{-r}\right)
       -O((a+n)^\alpha+1)
\]
$r$-free integers in the window. Indeed each other prime
removes at most its share plus one by coprimality.
This lower bound is positive for large $n$, since
$3r/4>1+\alpha\kappa$. Thus the zero class is forced.
It contains no marked site.

For $X^{1/4}<q\le X^{1-\beta}$ each class hits
$O_{e,L}((1+T)(1+X/q^r))$ marks. For each $j\le(1+T)/e<q$,
a unit class requires $p$ to lie in at most $r$ classes
modulo $q^r$, by lifting simple roots from the field of $q$
elements. A nonunit requires $p=q$. Summing the upper bounds
over these $q$ gives $o(\Nn)$, since $\kappa<\beta$
and $\kappa<(r-1)/4$.

\subsect{Coincidences}
For $q>X^{1-\beta}$ write $M_q$ for the largest number
of marks in any class modulo $q^r$. Two distinct marks
in one class require $q^r\le n$. If their associated prime
$p$ is the same, the difference is $(j-j')p^r$ with
$0<|j-j'|<q$, so $p=q$. Conversely if one mark has
$p=q$, every mark in its class has $p=q$.
Thus a triple in a class has three distinct associated
primes, all different from $q$.

\begin{prop}\label{prop:coincidence}
With the above choice of $\beta$ there is $\delta>0$ such that
\[
 \sum_{X^{1-\beta}<q\le X}(M_q-2)_+\ll X^{1-\delta}.
\]
Fix $0<c<e$. After discarding $o_c(\Nn)$ marks, simultaneously
for all $q^r>cn$, each class hits at most two remaining marks.
If $r\ge3$, two hits must then be associated with $p=q$.
For every $\eta>0$ the total number of classes with two hits,
summed over all $q^r>cn$, is $O_{c,\eta}(X^{1+\eta})$.
\end{prop}

We prove the proposition in the next two sections. The distinction
between a bound on the excess of the largest class and a count
of all pairs is important. For intermediate moduli we may
charge two hits for every prime. For the largest moduli we
need to know the probability of a double hit.

\subsect{The exponential moment}
Use Proposition~\ref{prop:coincidence}. For
$X^{1-\beta}<q\le(cn)^\alpha$, one class per modulus hits
at most $2\pi((cn)^\alpha)+o(\Nn)$ marks in total.
For $q^r>cn$ let $H_q$ be the weight of the remaining marks
hit by the chosen uniform class. A single hit has weight at
most $1-\alpha$ and a double hit has weight one.
Indeed for $r=2$ all weights are $1/2$, and otherwise any
double hit takes both marks of one prime. There are $O_L(\Nn)$
classes with a single hit for each $q$.

Let $z=n^{1-\gamma}$ for fixed $0<\gamma<1$. By independence,
$\log(1+u)\le u$ and the count of double hits,
\begin{equation}\label{eq:moment}
 \log\E z^{\sum_{q^r>cn} H_q}
 \ll_{c,\eta,e,L}
     \Nn z^{1-\alpha}\sum_{q^r>cn}q^{-r}
           + z X^{1+\eta}/n
 =o(\Nn).
\end{equation}
For the last step take $\eta<r\gamma$ and bound the sum of
reciprocals by $O_c(X^{1-r})$. One can first take finite
products and pass to the limit by monotone convergence.

The event giving the exact pattern implies
$\sum H_q\ge W-(2c^\alpha+o(1))\Nn$, even allowing repeated
hits at a site. Markov's inequality therefore gives
\[
 -\log s_r(a,n)\ge
 (1-\gamma)\big(W-(2c^\alpha+o(1))\Nn\big)\log n-o(\Nn).
\]
Let $\gamma,c$ decrease to zero at fixed $e,L$. Combine
with~\eqref{eq:coverupper},~\eqref{eq:prime}
and~\eqref{eq:sumlength}, then let $e\downarrow0$ and
$L\to\infty$. This proves~\eqref{eq:s} subject to the
proposition.

%% file: squares.tex
\section{Coincidences at prime squares}\label{sec:squares}

Throughout this section $r=2$. We count triples by mapping
them to an elliptic curve with three rational points of
order two. For pairs the corresponding curve is a conic.
Here we need the narrow region cut out by the window.

\subsect{Three hits give a point on an elliptic curve}
Let $J_q$ count unordered triples of marks lying in one
class modulo $q^2$, summed over all classes. Ordering a
triple from largest to smallest gives
\[
 up_1^2-vp_2^2=dq^2,\qquad up_1^2-wp_3^2=d'q^2,\qquad
 1\le d<d'\le X^2/q^2 .
\]
Here $u,v,w\ll_e 1+T$. For fixed $u,v,w,d,d'$ the number
of solutions under consideration is $O_\eta(X^\eta)$
for any $\eta>0$, uniformly in these coefficients.
Indeed, set
\[
 D=uvw,\qquad x=Du(p_1/q)^2,\qquad
 y=D^2p_1p_2p_3/q^3 .
\]
Then
\begin{equation}\label{eq:triple}
                  y^2=x(x-Dd)(x-Dd').
\end{equation}
The three roots are distinct and rational. Conversely $x$
recovers the reduced positive fraction $p_1/q$, hence both
primes, and the equations give the other two.

We use Naccarato \cite[Theorem~1.1]{Nac}, following
Bombieri and Zannier \cite{BZ}. For an elliptic curve
$E$ in the form $y^2=x^3+ax^2+bx+c$ over $\mathbb Q$
with a rational point of order two, the number of rational
points with $x$-height at most $B$ is at most
$B^{C/\log\log B}$ if $\log B\ge\max(\exp(1),c_0(1+\log H(E)))$,
with absolute constants. Here height on the line is the
maximum of the absolute reduced numerator and denominator,
and $H(E)$ is the projective height of $(1:a:b:c)$.
In~\eqref{eq:triple} both heights are bounded by fixed
powers of $X$. Taking $B=X^{C'}$ for a sufficiently large
fixed $C'$ proves the assertion.

On $X/(2H)<q\le X/H$ with $1\le H\le X^\beta$ always
restrict to $q>X^{1-\beta}$. There are $O(H^4)$ choices
for $d,d'$. Since $(M_q-2)_+^3\le6J_q$, H\"older gives
\begin{align*}
 \sum_q J_q&\ll_\eta X^\eta(1+T)^3 H^4,\\
 \sum_q(M_q-2)_+&\ll_\eta (X/H)^{2/3}
                   \big(X^\eta(1+T)^3 H^4\big)^{1/3}.
\end{align*}
The dyadic sum of the second bound is $O(X^{1-\delta})$
for some $\delta>0$, by $3\kappa+2\beta<1$ and a sufficiently
small $\eta$. For $q^2>cn$ the first bound gives at most
$O_{c,\eta}(X^{3\kappa+\eta})$ triples in total, so we may
discard all their members at cost $o_c(\Nn)$.

\subsect{Two hits and a conic}
Pairs associated with the same prime contribute at most $\Nn$
classes. For the others write the equation as
\begin{equation}\label{eq:pair}
 uP^2-vR^2=dQ^2,\qquad
 TX^2<uP^2\le(T+1)X^2,\qquad 1\le d\le1/c.
\end{equation}
Here $P,R,Q=q$ are distinct primes, $P,R\asymp X$,
$Q\le X$, and $u,v$ are squarefree. Put $U=1+T$.
For all $T\ge0$ we have $u,v\asymp_{e,L}U$, since each
is at least one, exceeds $T/L$ and is at most $U/e$.
We have $Q>u,v$ for large $n$, so $\gcd(u,v)\mid d$.

We give a count valid for $1\le U\le 2X^{1/3}$. There are
$O(U^2)$ choices of coefficients. To sum over them we
will use both the length of the interval for $P$ and
the upper bound on $Q$.

\begin{lem}\label{lem:conic}
For each fixed $u,v,d$ in this range the number of solutions
of~\eqref{eq:pair} under the stated restrictions is
\[
          O_\eta\big(U^\eta(1+\sqrt{X/U}+X/U^2)\big).
\]
\end{lem}

\begin{proof}
Divide by $h=\gcd(u,v,d)$ and put
$B=\operatorname{diag}(u,-v,-d)/h$. If the form has no
rational zero there is nothing to prove. Otherwise apply
Heath-Brown \cite[Theorem~1]{HB22} to this primitive
isotropic integral form. Its discriminant in that theorem
is $\Delta=4uvd/h^3\asymp U^2$. The solutions are primitive.
Each is given up to sign by
\[
 (P,R,Q)^{\mathsf t}=M(s^2,st,t^2)^{\mathsf t},
       \qquad (s,t)\in\mathbb Z^2 ,
\]
using at most $\tau(\Delta)$ nonsingular integer matrices $M$,
where $\tau$ counts divisors. They satisfy
\[
 M^{\mathsf t}BM=D J,\qquad
 J=\begin{pmatrix}0&0&1/2\\0&-1&0\\1/2&0&0\end{pmatrix},
 \qquad D^3=\Delta(\det M)^2 .
\]
By parts (ii) and (vi) of the theorem, $\det M\mid\Delta$
and primes dividing $\Delta/\det M$ occur to at least
the fourth power in $\Delta$. Since $u,v$ are squarefree,
all such primes divide $2d$, with bounded exponents. Thus
$D\asymp\Delta$.

The form $P(s,t)$ from the first row $(a,b,c')$ of $M$ is
definite. Indeed a real zero would force $R=Q=0$ and hence
$s=t=0$. Choose the overall sign making it positive.
Inverting the matrix identity gives
$4ac'-b^2=Dh/u\asymp U$ by the first diagonal entry of
$M J^{-1} M^{\mathsf t}=DB^{-1}$.

There are real linear coordinates $(x,y)$ with
\begin{equation}\label{eq:circle}
 P=x^2+y^2,\qquad \sqrt{v/u}\,R=x^2-y^2,\qquad
                   \sqrt{d/u}\,Q=2xy .
\end{equation}
After reducing $P$, the other two normalized forms $F,G$
satisfy $F^2+G^2=(x^2+y^2)^2$. Factor over $\mathbb C$.
Up to a constant of modulus one $F+iG$ is $(x+iy)^2$,
$(x-iy)^2$ or $x^2+y^2$. The last case contradicts
independence of the rows. An orthogonal change gives
\eqref{eq:circle}. Integer pairs $(s,t)$ map to a lattice
of covolume $\sqrt{4ac'-b^2}/2\asymp\sqrt U$ with shortest
nonzero length at least one, since $P$ is integral.

Now $x^2+y^2\asymp X$ and $|xy|\ll X/\sqrt U$,
so the smaller absolute coordinate is $O(\sqrt{X/U})$.
The interval for $P$ has length
$X/(\sqrt u(\sqrt{T+1}+\sqrt T))=O(X/U)$.
Hence the square of the larger coordinate varies over an
interval of length $O(X/U)$, and its absolute value over
one of length $O(\sqrt X/U)$. We have a bounded number
of rectangles of area $O(X/U^{3/2})$ and diameter
$O(\sqrt{X/U})$.

For lattice points on a line use the minimum length.
Otherwise triangulate their convex hull using all the
points as vertices, subdividing edges as necessary.
With $m$ vertices there are at least $m-2$ triangles,
each of area at least half the covolume by the determinant.
The bound per rectangle is therefore
$O(1+\sqrt{X/U}+X/U^2)$. Multiplying by
$\tau(\Delta)\ll_\eta U^\eta$ proves the lemma.
\end{proof}

Summing the bound of Lemma~\ref{lem:conic} gives
$O_\eta(U^\eta(U^2+\sqrt X\,U^{3/2}+X))$ pairs. This is
$O_\eta(X^{1+\eta})$ for $T\le X^{1/3}$, which finishes
Proposition~\ref{prop:coincidence} for $r=2$.

%% file: powers.tex
\section{Coincidences at higher prime powers}\label{sec:powers}

For $r\ge3$ the equation of a pair already has degree at
least three. We record the precise bound that will replace
the triple count. The argument uses torsion for cubics
and a rank estimate for twists of a fixed curve in higher
genus.

\begin{lem}\label{lem:ferm}
Fix $r\ge3$ and $C>0$. For any positive integers
$u,v,d\le X^C$ the equation
\begin{equation}\label{eq:ferm}
                        uP^r-vR^r=dQ^r
\end{equation}
has $O_{r,C,\eta}(X^\eta)$ primitive solutions in positive
integers at most $X^C$, for each $\eta>0$.
\end{lem}

\begin{proof}
If $3\mid r$, raise each variable to the power $r/3$, increasing the height exponent by a fixed factor.
This is injective and preserves primitivity.
In the resulting cubic put
\[
 A_1=u(P/Q)^3,\qquad A_2=v(R/Q)^3,\qquad D=4uv .
\]
Then $A_1-A_2=d$ and $(A_1+A_2)^2=d^2+4uv(PR/Q^2)^3$.
Consequently
\[
        x=DPR/Q^2,\quad y=D(A_1+A_2),\qquad
                     y^2=x^3+(Dd)^2 .
\]
The horizontal tangent at $(0,Dd)$ has triple intersection,
so this point has order three. Dujella
\cite[Corollary~1.3]{Duj} gives the bound
$B^{O(1/\log\log B)}$ for the number of rational points
with $x$-height at most $B$ on this family. We use her
result over $\mathbb Q$ with the prime three. A fixed power
of $X$ for $B$ exceeds both the heights in question and
the required lower bound $\max(\exp(\exp(1)),H(E))$ for large $X$.
The value of $y$ gives $A_1+A_2$ and hence recovers both
positive ratios. Primitivity then recovers the triple.

Otherwise choose a divisor $m$ of $r$ which is $4$ or a
prime at least $5$, and let $\ell$ be the prime dividing
$m$. Raise each variable to the power $r/m$.
The resulting smooth projective plane curve $C_{u,v,d}$
of degree $m$ has genus $g=(m-1)(m-2)/2\ge3$.
Write $C_0$ for the curve with the three coefficients
one, and $J,J_0$ for the respective Jacobians.
We show
\begin{equation}\label{eq:rank}
           \operatorname{rank}J(\mathbb Q)
               \ll_m 1+\omega(uvd),
\end{equation}
where $\omega$ counts distinct prime factors.

Fix a number field $K$ containing the $m$-th roots of
unity and the coordinates of $J_0[\ell]$. Over
$K((u/d)^{1/m},(v/d)^{1/m})$ the curves and hence their
Jacobians become isomorphic. This is a Galois extension
of $K$ of $\ell$-power degree at most $m^2$.
Thus the action on $J[\ell]$ factors through an
$\ell$-group. The module has a filtration with trivial
one-dimensional successive quotients over $\mathbb F_\ell$.
Indeed each nonzero such module has a nonzero fixed vector,
by counting orbits modulo $\ell$, and we can repeat in
the quotient.

Let $S$ consist of the infinite places and the places
of $K$ over $muvd$. Denote by $G_{K,S}$ the Galois group
of the maximal extension unramified outside $S$.
The curve has a smooth proper model away from $S$, by
the diagonal equation, and its Jacobian has good reduction
there \cite[IV, Proposition~4.1]{Milne}. The Kummer map gives
\[
       J(K)/\ell J(K)\hookrightarrow H^1(G_{K,S},J[\ell]).
\]
Indeed at such a place a point extends by properness and
its preimages under multiplication by $\ell$ form a finite
\'etale torsor over the local ring. Indeed the differential
on the abelian scheme is multiplication by the unit $\ell$
after translation. This gives the unramified
condition on the division points and the torsion.
By the cohomology exact sequence applied to the filtration,
the dimension on the right is at most
$2g\dim_{\mathbb F_\ell}H^1(G_{K,S},\mathbb F_\ell)$.

Identify the constant module $\mathbb F_\ell$ with
$\mu_\ell$ over $K$. By Kummer theory this last cohomology
group embeds into the classes in $K^\times/K^{\times\ell}$
with valuations divisible by $\ell$ outside $S$.
Dividing the divisor outside $S$ by $\ell$ and taking its
class maps these into the $\ell$-torsion of the class group
of the $S$-integers. The kernel is supplied by the $S$-units.
The class group here is a quotient of the fixed class group
of $K$, and the unit theorem gives dimension $O_m(1+\#S)$
modulo $\ell$-th powers. This proves~\eqref{eq:rank} since
$\#S\ll_m1+\omega(uvd)$ and, by Mordell--Weil, the rank
over $\mathbb Q$ is bounded by the dimension of $J(K)/\ell J(K)$.

Dimitrov, Gao and Habegger \cite[Theorem~1.1]{DGH} with
field degree one now give
$\#C_{u,v,d}(\mathbb Q)\le c_m^{1+\omega(uvd)}$ for a
constant $c_m$. As noted in \cite[p.~2]{DGH},
the bound in terms of rank for twists of a fixed curve,
the case used here, goes back to Silverman \cite{Sil}.
The bound is $O_{r,C,\eta}(X^\eta)$ by the divisor bound.
Each rational point gives at most one primitive positive
triple.
\end{proof}

For $q>X^{1-\beta}$ let $J_q$ count pairs of marks in
the same class with distinct associated primes.
Then $(M_q-2)_+^2\le 2J_q$ since a pair with a common
associated prime occupies its class alone.
An ordered pair of the first kind gives~\eqref{eq:ferm}
with three distinct primes, $Q=q$, $u,v\ll_e 1+T$ and
$1\le d\le (X/q)^r$.
On the same dyadic ranges as in Section~\ref{sec:squares},
Lemma~\ref{lem:ferm} and Cauchy--Schwarz give
\[
 \sum_q J_q\ll_\eta X^\eta(1+T)^2H^r,\qquad
 \sum_q(M_q-2)_+\ll_\eta X^{(1+\eta)/2}(1+T)H^{(r-1)/2}.
\]
By~\eqref{eq:beta} the dyadic sum of the second bound
has a power saving over $X$ for small enough $\eta$.
For $q^r>cn$ the first bound gives
$O_{c,\eta}(X^{2\kappa+\eta})$ pairs in total.
Discard both members of every such pair. The remaining
double hits require $p=q$, so there are at most $\Nn$
classes giving them. This proves the rest of
Proposition~\ref{prop:coincidence}.

%% file: signs.tex
\section{Restoring the signs}\label{sec:signs}

For every fixed mask of positive frequency, all sign assignments
on its surviving sites are equally frequent. To see this, restrict
the mask to primes below a fixed cutoff. Its indicator is periodic.
Multiply it by the product of
$(1+\sigma_j\lambda(b+j))/2$ over the prescribed sites,
where $\sigma_j\in\{-1,1\}$. On each progression of $b$,
every nonconstant term in the expansion has mean zero by
Vojdanovski \cite[Theorem~1]{V}. The linear forms on the
progression have the same positive slope and distinct intercepts,
so no two are proportional. The constant term gives a factor
$1/2$ per site. Letting the cutoff tend to infinity is valid
by the tail bound of Section~\ref{sec:price}, still at fixed
word length. Thus
\begin{equation}\label{eq:sign}
            d_r(a,n)=2^{-R_r(a+n)+R_r(a)}s_r(a,n).
\end{equation}

We need a uniform count with an error smaller than $X$.
For fixed $0<\theta<1$ use M\"obius inversion to write
\[
 R_r(a+n)-R_r(a)=
  \sum_{d\ge1}\mu(d)
  \left(\left\lfloor\frac{a+n}{d^r}\right\rfloor-
              \left\lfloor\frac a{d^r}\right\rfloor\right).
\]
For $d\le\theta X$ the contribution is
$\rho_r n+O(\theta X)+o_\theta(X)$ by rounding and
$\sum_{d>y}\mu(d)d^{-r}=o(y^{1-r})$ from the prime
number theorem. For $d>\theta X$ interchange summations.
We obtain sums of $\mu(d)$ on
\[
 \big(X(T/j)^\alpha,X((T+1)/j)^\alpha\big]\cap(\theta X,\infty),
 \qquad 1\le j\le(1+T)\theta^{-r}.
\]
Their total length is $O_{\theta,r}(X)$ by the estimate
in~\eqref{eq:sumlength} with upper index $(1+T)\theta^{-r}$.
All nonempty intervals have endpoints between $\theta X$
and $O_r(X^{1+\alpha\kappa})$.

At current left endpoint $Y$ take successive subintervals
of length $Y^{2/3}$ until a shorter remainder is left.
By Matom\"aki, Shao, Tao and Ter\"av\"ainen
\cite[Theorem~1.1(i)]{MSTT} with constant phase, each
full piece contributes $o(Y^{2/3})$ uniformly. Their
range includes this exponent since $5/8<2/3<1$.
The shorter pieces together cost
$O_{\theta,r}((1+T)X^{(2/3)(1+\alpha\kappa)})=o(X)$,
as $\kappa+(2/3)(1+\alpha\kappa)<1$ throughout our range.
Now let $\theta\downarrow0$ to obtain
\[
             R_r(a+n)-R_r(a)=\rho_r n+o(X).
\]
Together with~\eqref{eq:sign} and~\eqref{eq:s} this proves
\eqref{eq:d} and finishes Theorem~\ref{th:all}.

%% file: typical.tex
\section{Information in a typical block}\label{sec:typical}

We now draw the word whose frequency is being evaluated.
For a random block we can bound the list of residue classes
consistent with its zeros. This replaces the estimates on
curves used for a prescribed start.
For comparison, in the multiperiodic processes of
D\k ebowski \cite[Theorems~13--15]{Deb}, a symbol in
the sample identifies its period index and lets one recover
the corresponding random seed. Here a zero records only
that some class removed the site. Several classes could
account for the same observation.

Let $\cB$ be an infinite family of pairwise coprime integers
greater than one. In this section put
\[
 N(x)=\#\{b\in\cB:b\le x\},\qquad
 \frac{N(tx)}{N(x)}\longrightarrow t^\alpha\quad(t>0),
                       \qquad 0<\alpha<1.
\]
Thus $N$ is regularly varying of index $\alpha$.
Let $A_b$ be independent uniform residues modulo $b$.
For $n\ge0$ let $S_n$ consist of the sites of $[1,n]$
avoiding them all, with $S_0=\varnothing$. Write $p_n$ for
the law of $S_n$. We use the same classes for all lengths.
Put
\[
 \rho_{\cB}=\prod_{b\in\cB}(1-1/b),\qquad B_n=\Nn\log n,
 \qquad f(k)=\min(1,(1-\alpha)k).
\]
Let $g(m)=\E f(\card{S_m})$ at integers $m\ge0$, extended
by linear interpolation between integers.

\begin{thm}\label{th:info}
For this family of moduli,
\begin{equation}\label{eq:info}
 \frac{-\log p_n(S_n)}{B_n}\longrightarrow
 C_{\cB}:=\int_0^\infty g(1/t)\alpha t^{\alpha-1}\dd t
      \qquad\text{almost surely and in }L^1 .
\end{equation}
In particular $H(S_n)\sim C_{\cB}B_n$, where
$H$ denotes Shannon entropy in nats.
For the random word with independent fair signs at the
surviving sites, its information equals
\[
              \rho_{\cB}n\log2+(C_{\cB}+o(1))B_n
\]
almost surely, with the same expansion in mean.

More precisely, for each $\epsilon>0$ there is $\delta>0$
such that, for all sufficiently large $n$,
\begin{equation}\label{eq:deviation}
 \pr\big\{\big|-\log p_n(S_n)/B_n-C_{\cB}\big|>\epsilon\big\}
                                \le \exp(-n^\delta).
\end{equation}
The almost sure limit in~\eqref{eq:info} holds uniformly
over the translates of $[1,n]$ for each deterministic
sequence of finite nonempty sets of starts $F_n\subset\mathbb Z$ with
$\log\card{F_n}=O_\eta(n^\eta)$ for every $\eta>0$.
For the signed expansion we may take $\card{F_n}=O(n^D)$
for any fixed $D$. The full process on $\mathbb Z$ uses one
draw of the classes and, in the signed case, one family
of signs. Each translated block is read back on $[1,n]$.
\end{thm}

We have $\Nn=n^{\alpha+o(1)}$ and
\begin{equation}\label{eq:tau}
       \tau_{\cB}(y):=\sum_{b>y}\frac1b
          \sim\frac{\alpha}{1-\alpha}\frac{N(y)}y .
\end{equation}
For the first fact iterate the ratio estimate at $t=2$
and use monotonicity. For the second, integrate by parts
and use dominated convergence. A dominating bound
$N(ty)/N(y)\ll_\xi t^{\alpha+\xi}$ for $t\ge1$ and $y$
large follows from the same iteration with $0<\xi<1-\alpha$.
In particular $\rho_{\cB}>0$. The integral is positive and
finite since $g\le1$ and $g(x)=(1-\alpha)\rho_{\cB}x$ on
$[0,1]$.

\subsect{The number of new deletions}
Fix $0<e<1<L$. Process $b$ in increasing order. For each
residue $v$ let $D_{b,v}$ be the sites of its class still
present just before $b$, and put $k_b=\card{D_{b,A_b}}$.
On $en<b\le Ln$ all the sizes are at most $K=\lceil 1/e\rceil$.
Uniformly in the previous classes,
\begin{equation}\label{eq:cond}
                  \E(f(k_b)\mid A_{<b})=g(n/b)+o(1).
\end{equation}
Indeed keep first only the moduli $d\le w$ for fixed $w$.
The representatives $1\le v\le b$ split into two intervals
according to the two possible lengths of the progression
$v+jb$ in the block. Each $d$ excludes from its indices
the residue $(A_d-v)b^{-1}\bmod d$. These residues have
the product uniform distribution over a period
$\prod_{d\le w}d$ of $v$ by coprimality. The total endpoint
error divided by $b$ is $O_w(1/b)$. The two lengths have
exactly the weights in linear interpolation. The intervening
moduli affect at most $n\tau_{\cB}(w)+N(Ln)$ representatives,
and truncating the model on $K$ sites costs at most
$K\tau_{\cB}(w)$ in probability. Divide the first estimate
by $b$, and let $n$ and then $w$ tend to infinity.

Let $U_n=\sum_{en<b\le Ln} f(k_b)$ and write
$C(e,L)$ for the integral in~\eqref{eq:info} over $[e,L]$.
The differences from the conditional means in~\eqref{eq:cond}
are bounded by one and have conditional mean zero. The normalized counting
measures for $b/n$ converge on the band to $\alpha t^{\alpha-1}\dd t$
by regular variation. Hence
\begin{equation}\label{eq:band}
 \frac{U_n}{\Nn}=C(e,L)+o(1)+Z_n,\qquad
                \pr\{\lvert Z_n\rvert>\xi\}\le 2\exp(-c_{L,\xi}\Nn),
\end{equation}
where $\xi>0$ is fixed and the $o(1)$ is uniform in the
classes. Indeed the conditional exponential moment at $t$
of each difference is at most $\cosh t\le\exp(t^2/2)$
by convexity on $[-1,1]$. Iterate and apply Markov with
a small fixed $t$ of either sign.

\subsect{An upper bound by describing the set}
Send all residues up to $en$. For the band send each
$k_b$ and, when $f(k_b)=1$, the residue $A_b$.
Then send a single set of size $m$ containing exactly the
sites first deleted in the band with $f(k_b)<1$ or first
deleted beyond $Ln$. These data recover the set $S_n$.
Indeed removing a transmitted residue class in full only
removes sites absent in the final set.

Assign the data a probability by choosing each transmitted
residue uniformly, each size in the band uniformly in
$\{0,\ldots,K\}$, the final size uniformly in $\{0,\ldots,n\}$
and the final set uniformly among sets of that size.
The rule whether to send a residue depends only on the
size just sent. This defines a probability on descriptions.
Let $L_n$ be the negative logarithm of the assigned mass of
the actual description. Then
\begin{equation}\label{eq:code}
 \pr\{-\log p_n(S_n)>L_n+t\}\le e^{-t},
 \qquad \E[-\log p_n(S_n)]\le\E L_n .
\end{equation}
In fact $\E[e^{-L_n}/p_n(S_n)]\le1$ by summing over
descriptions and using that each determines a single output.
Apply Markov's inequality and Jensen's inequality respectively.

Let $V_n$ count sites first deleted beyond $Ln$. Then
\[
  m=V_n+\sum_{\substack{en<b\le Ln\\ f(k_b)<1}} k_b,\qquad
 \log\binom nm\le m(1+\log(n/\Nn))+\Nn
\]
by $m\log(\Nn/m)\le\Nn$. Each full residue in the band
costs $\log n+O_{e,L}(1)$ and the sizes together cost
$O_{e,L}(\Nn)+O(\log n)$. We obtain
\begin{equation}\label{eq:desc}
 \frac{L_n}{B_n}\le
 e^\alpha+\frac{U_n}{\Nn}+
              (1-\alpha+o(1))\frac{V_n}{\Nn}+o_{e,L}(1).
\end{equation}
For $b>Ln$ the whole chosen class hits at most one site.
The sum of these hit indicators, allowing multiplicity
across moduli, dominates $V_n$. They are independent with
total mean $v_n=n\tau_{\cB}(Ln)$, so
$\E 2^{V_n}\le\exp(v_n)$.
In particular $\pr(V_n>2v_n)\le\exp(-(2\log2-1)v_n)$.
By~\eqref{eq:tau} the ratio $v_n/\Nn$ tends to
$\alpha L^{\alpha-1}/(1-\alpha)$.

\subsect{A lower bound by listing the possible classes}
Given the final set $S_n$ and the previous classes, list
the residues $v\bmod b$ for which $D_{b,v}$ misses $S_n$.
Divide the list by size $k=\card{D_{b,v}}$ and let $L_{b,k}$
denote the number in each part. The true class is listed.
For $1\le k\le K$ and every integer $m\ge1$,
\begin{equation}\label{eq:list}
 \pr\{L_{b,k}>1+(m-1)kK\mid A_{\le b}\}
       \le \binom bm\,\tau_{\cB}(b)^{km}.
\end{equation}
Indeed fix the classes through $b$. For a false candidate
$v$ in this part of the list, choose one later modulus
witnessing the deletion of each of its $k$ sites.
These $k$ moduli are distinct. If $d>b$ hit two sites,
$d\mid(j-j')b$ would imply $d\mid j-j'$ while
$0<|j-j'|\le K<d$. Different candidates may share a
witness, but a given later modulus hits at most $K$ sites
of the entire block.

Take a maximal family of false candidates with pairwise
disjoint witness sets. Each member accounts for at most
$kK$ candidates sharing any of its witnesses, itself included.
By maximality this covers all false candidates in the part.
Thus on the event in~\eqref{eq:list} one can select $m$
false candidates with $km$ distinct witnesses. For each
fixed selection, sum over injections of the $km$ sites
into later moduli. Independence bounds the sum by
$\tau_{\cB}(b)^{km}$. The choices of residues cost at most
$\binom bm$. One may first stop at a finite modulus and
then pass to the increasing limit, since each such selection
needs only finitely many witnesses.

Given a candidate final set $s$, define a probability
$q(\cdot\mid s)$ on the vector $A=A_{\le Ln}$ as follows.
Use uniform classes up to $en$. In the band choose a
nonempty part of the list uniformly, then a member
uniformly. Use the uniform law if no part is available.
The log likelihood ratio at the actual draw satisfies
\[
 G=\log\frac{q(A\mid S_n)}{\pr(A)}
 \ \ge\sum_{en<b\le Ln}\big(\log b-\log(K+1)-\log L_{b,k_b}\big),
\]
where $\pr(A)$ denotes the mass of the drawn vector.
Each summand is at least $-\log(K+1)$. Also
\begin{equation}\label{eq:dec}
 \E[e^G p_n(S_n)]
 =\sum_s p_n(s)\sum_a q(a\mid s)\pr(S_n=s\mid A=a)\le1.
\end{equation}
Consequently $-\log p_n(S_n)\ge G-t$ except with
probability at most $e^{-t}$.

Fix $0<\xi<1$. For $k\ge1$ use~\eqref{eq:list} with
$m=\lfloor n^{1-f(k)+\xi}/(2K^2)\rfloor$. Since
$b\,\tau_{\cB}(b)^k\le n^{1-f(k)+o(1)}$ uniformly,
\[
 \pr\{L_{b,k}>n^{1-f(k)+\xi}\}
   \le\left(\frac{\exp(1)b\,\tau_{\cB}(b)^k}{m}\right)^m
   \le n^{-\xi m/2}
\]
for large $n$. For $k=0$ use $L_{b,0}\le b$. Thus, except
with probability at most $\exp(-n^{\xi/2})$ after a union
over all $b,k$ in the band, every summand in the bound for
$G$ is at least $(f(k_b)-\xi)\log n-O_{e,L}(1)$.
Taking $t=\xi B_n$ in~\eqref{eq:dec} gives, outside this
exceptional set and one of probability $e^{-\xi B_n}$,
\[
       \frac{-\log p_n(S_n)}{B_n}
         \ge \frac{U_n}{\Nn}-O_L(\xi)-o_{e,L}(1).
\]

\subsect{Convergence}
For any fixed margin $\epsilon>0$, first choose $e,L$ so that
the tails of the integral and the costs $e^\alpha$ and
$\alpha L^{\alpha-1}$ are small compared with $\epsilon$.
Then choose $\xi$ sufficiently small. The two probability comparisons,
\eqref{eq:band} and the exponential bound on $V_n$ give
\eqref{eq:deviation}, since $\Nn=n^{\alpha+o(1)}$.
Use stationarity, the union bound over $F_n$ and
Borel--Cantelli for a sequence of margins tending to zero
to obtain uniform almost sure convergence.
Equations~\eqref{eq:code}
and~\eqref{eq:desc} give a limsup for the normalized
expectation of at most $e^\alpha+C(e,L)+\alpha L^{\alpha-1}$.
Letting the band expand and using nonnegativity proves
$L^1$ convergence.

The signed information adds exactly $\card{S_n}\log2$.
For each fixed even $k\ge2$,
\[
          \E\big|\card{S_n}-\rho_{\cB}n\big|^k
                          \le n^{k\alpha/2+o(1)}
\]
by Gorodetsky, Mangerel and Rodgers
\cite[Propositions~1.7, 1.8 and Theorem~1.10]{GMR}.
Indeed at fixed $n$ the count has the limiting law in
their moments by the same argument as in
Section~\ref{sec:price}. Their index concerns the semigroup
generated by $\cB$. Its count up to $x$ lies between
$N(x)$ and $x^\beta\prod_b(1-b^{-\beta})^{-1}$ for every
$\beta>\alpha$, giving index $\alpha$.
The second moment gives an $o(B_n)$ error in mean absolute
value, and taking $k>2(D+2)/\alpha$ gives that error almost
surely over $O(n^D)$ translates by Markov, a union bound
and Borel--Cantelli. This finishes
Theorem~\ref{th:info}.

%% file: limit.tex
\section{Approach to the typical value}\label{sec:limit}

Return to $\cB=\{p^r:p\ \text{prime}\}$. We identify the
limiting value of $F_r$ both in terms of gaps and as the
constant in Theorem~\ref{th:info}.

\begin{prop}\label{prop:rate}
Condition the random sieve on the survival of zero and
let $D_j$ be the position of the $j$-th surviving positive
integer. With expectation under this conditioning,
\begin{align}
 C_{\cB}
   &=\frac{\rho_r}{1-\alpha}\big(
       (1-2\alpha)\E D_1^{1-\alpha}
                   +\alpha\E D_2^{1-\alpha}\big),\label{eq:neighbor}\\
 F_r(T)&=C_{\cB}+O_{r,\eta}\big(T^{-(r-1)/(r+1)+\eta}\big)
                  \qquad(T\ge2,\ \eta>0).\label{eq:rate}
\end{align}
\end{prop}

In particular $c_*=2C_{\cB}=2\rho\,\E\sqrt{D_2}$ for squares.
The factor two comes from $\pi(\sqrt n)\log n\sim2\sqrt n$.
Thus this identification gives~\eqref{eq:typical-first}.

For all $r\ge2$ the prefix coefficient is strictly below
the typical one. Indeed $g(1)=(1-\alpha)\rho_r$ and
$g(2)\ge\rho_r$, since $f(j)\ge j/2$ for $0\le j\le2$.
Keeping the first two increments in the integral of
$g'(x)x^{-\alpha}$ gives
\[
 C_{\cB}\ge\rho_r\left(1+\frac{\alpha}{1-\alpha}
                              (2^{1-\alpha}-1)\right).
\]
For $r=2$ this is $6\sqrt2/\pi^2>F_2(0)$. For $r\ge3$
it exceeds one by $\zeta(r)-1\le 2^{-r}(1+2/(r-1))$
and $(r+1)2^{-r}<2^{1-1/r}-1$.

\begin{proof}
The probability that $S_m$ has at most one site is at most
$\exp(-c_r m\log m)$ for large $m$.
Indeed the prime powers up to $m$ leave at least
$m(1-\sum_{j\ge2}j^{-r})-O(m^\alpha)$ sites by a union
bound. To leave at most one, the larger powers must hit
all but at most one of these by distinct moduli. Sum over
injections as in the proof of~\eqref{eq:list} and use~\eqref{eq:tau}.
This also bounds the conditional tail of $D_2$ up to
the factor $1/\rho_r$.

Add the site zero to the block $[1,m-1]$. By stationarity
and the successive increments $1-\alpha,\alpha,0,\ldots$
of $f$,
\[
 g(m)-g(m-1)=\rho_r\big((1-2\alpha)\pr(D_1\ge m)
                             +\alpha\pr(D_2\ge m)\big).
\]
Integration by parts gives
$C_{\cB}=\int_0^\infty g'(x)x^{-\alpha}\dd x$,
with zero boundary terms. Sum on unit intervals to
obtain~\eqref{eq:neighbor}.

\subsect{A discrepancy bound for short words}
Write $\nu=(1-\alpha)/(1+\alpha)$. For integer
$m\le 2\log Y$ and any function $H$ of a block of $m$
$r$-free indicators with values in $[0,1]$,
\begin{equation}\label{eq:short}
 \sum_{1\le u\le Y} H\big(z_r^2[u,m]\big)
            =Y\E H(S_m)+O_{r,\eta}(Y^{1-\nu+\eta}).
\end{equation}
We identify sets with their indicators. For a fixed number of
prescribed sites compare \cite[Lemma~2.5]{GMR}. We give
the uniform estimate needed here by stopping an
inclusion-exclusion expansion.

Take $\alpha<b<1$, $Z=Y^{1/(1+b)}$ and discard moduli
$p^r>Z$ in both models. The cost in each mean is
$O(m Z^{b-1})$ by the union bound of Section~\ref{sec:price}.
For a deterministic choice of residues let $U_d$ remove
the sites in the chosen class modulo $d=p^r$.
It acts on signed measures on subsets by pushforward and
has $\ell^1$ operator norm at most one. Start from unit mass
on the full set. Expand the operators in increasing order as
$I+(U_d-I)$, stopping on each branch as soon as the product
$D$ of moduli selected for the differences exceeds $Z$.
Leave all later operators intact on that branch.

If $j$ differences were selected, their norm is at most
$2^j$ and there are at most $m^j$ relevant residue vectors,
since an empty class gives zero difference. Each vector
has probability $1/D$ in the random sieve and $1/D+O(1/Y)$
for uniform integer starts, by the Chinese remainder theorem.
On branches reaching the end with $D\le Z$ subtract the
two probabilities. On stopped branches bound the two norms
separately, since later classes may depend on the selected
residues. This gives bounds $O((2m)^j/Y)$ and
$O((2m)^j(1/D+1/Y))$ respectively.
Each selected set determines at most one branch and
$D\le Z^2$. The sum is therefore at most a constant times
\[
 \big(Z^{b-1}+Z^{2b}/Y\big)
                     \prod_p(1+2m/p^{rb}).
\]
Choose $\alpha/b<t<1$. The logarithm of the product is
$O_t(m^t\sum_p p^{-rbt})=o(\log Y)$ using
$\log(1+z)\ll_t z^t$. Choose $b$ sufficiently close
to $\alpha$ to prove~\eqref{eq:short}.

\subsect{Averaging the moving interval}
Put $w(x)=\alpha x^{-1-\alpha}$, and compare
$f(R_r((T+1)x)-R_r(Tx))$ with $g(x)$ against $w(x)\dd x$.
We may take $T$ large and $M=\lfloor\log T\rfloor$.

For $0<x\le1$ the count is at most one. Its integral
before applying $f$ equals
\[
 ((T+1)^\alpha-T^\alpha)
          \sum_{\substack{m\le T\\m\ \rfr}}m^{-\alpha}+O_r(1/T).
\]
Only an integer in $(T,T+1]$ can give the last error.
The elementary estimate $R_r(y)=\rho_r y+O_r(y^\alpha)$
by M\"obius inversion and partial summation give
$\rho_r T^{1-\alpha}/(1-\alpha)+O_r(\log(2T))$
for the sum. Multiplying by $1-\alpha$ and subtracting
the integral of $g$ leaves $O_r(T^{\alpha-1}\log(2T))$.

On $1\le x\le M$, divide into cells $u\le Tx<u+1$.
At fixed length $x_0$, averaging the transformed count
over the fractional part of $Tx$ in a full cell gives the
linear interpolation at $x_0$ of
\[
                     f(R_r(u+m)-R_r(u)),\qquad m=1,2,\ldots .
\]
Indeed the count uses $\lfloor x_0+\{Tx\}\rfloor$ sites.
Bound the length on the cell by its two endpoints.
The interpolated slopes have absolute value at most one.
Replacing the transformed count under the integral by its
interpolation at $x$ therefore costs $O(1/T)$ in total,
including the variation of $w$ and the two partial cells.
For each integer $m$ the weight is now
$w(x)(1-|x-m|)_+$ on $[1,M]$ and has bounded variation
uniformly in $m$. By~\eqref{eq:short} for partial sums
between $T$ and $TM$, partial summation replaces each
transformed count by its mean at cost
$O_{r,\eta}((TM)^{1-\nu+\eta}/T)$. This gives the integral
of $g$.

For $x\ge M$ a deficit from one requires fewer than two
survivors among the first $M$ sites. In the random model
its probability is $O_{r,A}(T^{-A})$ for every fixed $A$,
by the beginning of this proof. For $U\le x<2U$, $U\ge M$,
use~\eqref{eq:short} for the number of such arithmetic
blocks up to $2UT$, multiplied by $w(U)/T$.
Sum over $U=2^j M$. This costs $O_{r,\eta}(T^{-\nu+\eta})$
for small $\eta>0$. Taking a smaller $\eta$ in the
intermediate bounds absorbs all logarithmic factors,
proving~\eqref{eq:rate}.
\end{proof}

%% file: extrema.tex
\section{The extremum at fifteen quarters}\label{sec:extrema}

The limit in~\eqref{eq:rate} gives no explicit cutoff beyond
which $A$ stays below $A(15/4)$. We use a separate bound
for $T\ge10^6$ in Section~\ref{sec:tail}. On the finite
range the following formula gives the breakpoints and
controls interpolation between computed values.

Let $b_1,b_2,\ldots=1,2,3,5,6,7,10,\ldots$ be the positive
squarefree integers in increasing order. Then
\begin{equation}\label{eq:gaps}
 A(T)=(1+1/\sqrt2)\sqrt{T+1}
   -\sum_{j\ge1}\left(\sqrt{T/b_j}-\sqrt{(T+1)/b_{j+2}}\right)_+ .
\end{equation}
Indeed put $h=1/\sqrt x$ in~\eqref{eq:A} and write
$U_j=\sqrt{(T+1)/b_j}$, $V_j=\sqrt{T/b_j}$.
We are integrating the number of intervals $(V_j,U_j]$
containing $h$, capped at two. Add them in order.
For $h$ in the new interval the earlier intervals containing
it form a terminal segment of the earlier indices.
For $j\ge3$ the gain is therefore
$U_j-V_j-(U_j-V_{j-2})_+$.
For the first two it is $U_j-V_j$. Summing to $J$
and using $z_+=z+(-z)_+$ leaves the first two $U_j$,
the negative terms of~\eqref{eq:gaps} through $J-2$,
and the boundary terms $-V_{J-1}-V_J$.
These tend to zero. Only finitely many terms of the sum
can be active on any compact interval, since
$b_{j+2}/b_j\to1$.

The breakpoints are $t_j=b_j/(b_{j+2}-b_j)$. Between them
$A(T)=a\sqrt{T+1}-b\sqrt T$ with $a>0$, $b\ge0$.
The derivative has the sign of $a\sqrt{T/(T+1)}-b$,
a strictly increasing function. Thus an interior point of
such a piece cannot maximize $A$. Also $A(T)/\sqrt{1+T}$
is nonincreasing, even if we truncate the sum.

\subsect{From zero to twenty}
It suffices to include pairs $(u,v)=(b_j,b_{j+2})$ with
$u\le10^4$. Indeed $(u,1.05u]$ has at least
\[
        (u/20)(1-\sum_{d\ge2}d^{-2})-1-\sqrt{1.05u}>2
                      \qquad(u\ge10^4)
\]
squarefree integers by a union bound. There are $43$ terms
starting by $20$, counted with multiplicities. The first
break is at $1/2$. At $T=15/4$ the positive terms come
from
\[
 (1,3),\ (2,5),\ (3,6),\ (6,10),\ (7,11),\
 (5,7),\ (10,13),\ (11,14).
\]
The term for $(15,19)$ starts there. Substitution gives
the interval for $A(15/4)$ in Theorem~\ref{th:main}.
All other endpoints give less than $2.1914$. Up to the
first break $A$ is strictly increasing. On every following
piece $[l,t]$ up to $20$ the finite check gives
$\sqrt{(1+l)/(1+t)}\,A(t)>1.71$, a lower bound for the
whole piece.

\subsect{From twenty to one million}
Let $A_0$ use only $b_j\le 24\cdot10^6$ in~\eqref{eq:gaps}.
By telescoping,
\[
 0\le A_0(T)-A(T)\le
 \sqrt{T+1}\sum_{b_j>24\cdot10^6}(b_j^{-1/2}-b_{j+2}^{-1/2})
 \le\frac{2\sqrt{T+1}}{\sqrt{24\cdot10^6}}<0.41 .
\]
Use the grid $k/1000$ starting at $k=20000$ and replacing
$k$ by $\min(10^9,\lfloor501k/500\rfloor)$ until the upper
endpoint is reached. At the $5423$ grid points we get
$2.16<A_0<2.189$. By monotonicity after division by
$\sqrt{1+T}$, multiplying the two bounds respectively by
$\sqrt{500/501}$ and $\sqrt{501/500}$ gives
$2.15<A_0<2.1915$ throughout the interval.
This excludes both extrema.

\subsect{Checking the finite inequalities}
The supplied program \texttt{profile.py} sieves by all
integer squares greater than one and retains two successors
of the last squarefree number under consideration.
For each pair $(u,v)$ form the first index with
$(v-u)k\ge1000u$. For fixed $v-u$ this index is
nondecreasing in $u$. Add $1/\sqrt v$ and $1/\sqrt u$
to two arrays at that index if it exists. Cumulative sums,
including the initial coefficient $1+1/\sqrt2$ in the
first, give the coefficients of $A_0$ at the grid points.
The smaller range uses the exact rational breakpoints.

For a rational $x\ge0$ bound $\sqrt x$ by consecutive
multiples of $1/S$, $S=10^{23}$, using the integer square
root of $\lfloor S^2x\rfloor$. After $j$ terms the respective
coefficient errors are at most $(j+2)/S$ and $j/S$.
Use opposite endpoints for the two products in the difference.
The check uses only integers and rationals.

%% file: tail.tex
\section{An explicit bound on the rest of the half-line}\label{sec:tail}

We prove
\begin{equation}\label{eq:large}
                       1.71<A(T)<2.1915\qquad(T\ge10^6).
\end{equation}
In~\eqref{eq:A} write $w(x)=1/(2x^{3/2})$ and split the
integral at $x=2$. For small lengths we estimate the mean
count directly. For the upper bound on larger lengths, the
loss from capping the count matters. We first sieve by $4$
and $9$ and use five further primes only where the cap
has ceased to help.

\subsect{The part up to two}
For $Y\ge2\cdot10^6$,
\begin{equation}\label{eq:weighted}
 \left|\sum_{m\le Y}\frac{\mu^2(m)}{\sqrt m}-2\rho\sqrt Y\right|
 \le6 .
\end{equation}
To see this write $\sum_{j\le z}j^{-1/2}=2\sqrt z-D+E(z)$
for $z\ge1$, with $0\le D\le2$, $|E(z)|\le\sqrt{2/z}$.
Indeed $2\sqrt k-\sum_{j\le k}j^{-1/2}$ increases to a limit
$D\le2$ by integral comparison. The increment at $k+1$ is
at most $1/(4k^{3/2})$, so the remaining sum is at most
$1/\sqrt k$, also a bound on the change of $2\sqrt z$ from
$k$ to $k+1$. Insert $\mu^2(m)=\sum_{d^2\mid m}\mu(d)$.
The errors in~\eqref{eq:weighted} are at most
$2\sqrt Y/\lfloor\sqrt Y\rfloor$ from the main term,
$2$ from $D$ and $\sqrt2$ from $E$.
For $D$ use $\big|\sum_{d\le y}\mu(d)/d\big|\le1$
for $y\ge1$, by $\sum_{d\le y}\mu(d)\lfloor y/d\rfloor=1$
and separating $d=1$ in the fractional parts.

There is no capping for $x\le2$. This part of the integral is
\[
 (\sqrt{T+1}-\sqrt T)\sum_{m\le2T}\frac{\mu^2(m)}{\sqrt m}
 +\sum_{2T<m\le 2(T+1)}\mu^2(m)
                     \left(\sqrt{(T+1)/m}-1/\sqrt2\right).
\]
The last sum is between zero and $1/T$.
On replacing the sum up to $2T$ by $2\rho\sqrt{2T}$ the
first term becomes
$\sqrt2\rho\cdot 2/(1+\sqrt{1+1/T})$, below $\sqrt2\rho$
by at most $1/T$. Thus the two boundary errors have opposite
signs. By~\eqref{eq:weighted} the displayed expression differs from
$\sqrt2\rho$ by at most $3/\sqrt T+1/T$.

\subsect{The lower bound}
For $x\ge2$ retain only the first two integers strictly
above $Tx$. Their contribution is at least
\[
 \sqrt T\sum_{m>2T+2}\mu^2(m)
       \big((m-2)^{-1/2}-m^{-1/2}\big)
 \ge\sqrt T\sum_{m>2T+2}\mu^2(m)m^{-3/2}.
\]
By rounding and summing the tail in M\"obius inversion,
$|R(y)-\rho y|\le2\sqrt y+2$ for $y\ge2$.
Partial summation at $Y=2T+2$ bounds the last expression
from below by
\[
              2\rho\sqrt{T/Y}-\sqrt T(5/Y+4/Y^{3/2}) .
\]
Together with the part up to two, this exceeds $1.71$,
using $\rho>0.6079$ and $2T<Y\le(2+2\cdot10^{-6})T$.

\subsect{A local majorant}
Let $J_m(u)=\{1\le i\le m:4\nmid u+i,\ 9\nmid u+i\}$
for integers $2\le m\le6$. If $\card{J_m(u)}>2$, put
$G_m(u)=2$. Otherwise take $P=\{5,7,11,13,17\}$ and put
\[
 G_m(u)=\sum_{i\in J_m(u)}
 \left(1-\sum_{p\in P}\ind_{p^2\mid u+i}
             +\sum_{\substack{p,q\in P\\p<q}}\ind_{p^2q^2\mid u+i}\right).
\]
This majorizes $\min(2,R(u+m)-R(u))$ by the first two
Bonferroni corrections. We have $G_6=2$, since $4$ and
$9$ remove at most three sites in six.
Let $c_m$ be twice the number of $u\bmod36$ with
$\card{J_m(u)}>2$ and let $d_m$ sum $\card{J_m(u)}$
over the other residues. The five pairs $(c_m,d_m)$ are
\[
                       (0,48),\ (12,54),\ (48,24),\ (66,6),\ (72,0).
\]
By the Chinese remainder theorem the periodic mean is
\[
 \bar G_m=(c_m+v d_m)/36,\qquad
 v=1-\sum_{p\in P}p^{-2}+
           \sum_{\substack{p,q\in P\\p<q}}(pq)^{-2}<0.924 .
\]
On any interval of integers the sum of $G_m-\bar G_m$
has absolute value at most $72+15d_m$. Indeed the term
independent of $P$ consists of $c_m+d_m\le72$ residue
indicators with multiplicities. Each further term combines
one residue modulo $36$ with five single or ten double
conditions, each giving one progression. Each progression
has discrepancy at most one. The bound extends to integrals
of $G_m(\lfloor y\rfloor)-\bar G_m$ over real intervals
by linear interpolation of partial sums.

\subsect{Integrating the majorant}
For $2\le x\le6$ take $h_m(x)=(1-|x-m|)_+$,
$2\le m\le6$. Beyond six put $h_6=1$ and the others zero.
The part of~\eqref{eq:A} above two is at most
\begin{equation}\label{eq:hat}
       \sum_{m=2}^6\int_2^\infty h_m(x)G_m(\lfloor Tx\rfloor)
                  w(x)\dd x+3/T .
\end{equation}
On a full cell $u\le Tx<u+1$ inside $[2,6]$, increase the
length in the true capped count to the right endpoint
of the cell. This count increases weakly with the
fractional part of $Tx$. Since $w$ is decreasing, its
weighted average is at most the unweighted average, by
Chebyshev's integral inequality. The latter is the
interpolation of the true capped counts at the right
endpoint. Replacing this by the interpolation at $x$ costs
at most $1/T$ since the slopes are at most one. Now apply
the majorants at integer lengths. The two partial cells
cost at most $4w(2)/T$. For $x\ge6$ use the cap.
In particular we need no monotonicity of $G_m$ in $m$.

For $2\le m\le5$, $h_mw$ has interval superlevel sets
and maximum $w(m)$. Integrating the discrepancy bound over
these levels gives an error at most
\[
              T^{-1}\sum_{m=2}^5 (72+15d_m)w(m)<260/T
\]
for replacing all $G_m$ by their means. The integrals
$I_m=\int_2^\infty h_m w$ are
\begin{align*}
 I_2&=1/\sqrt2-2(\sqrt3-\sqrt2),\qquad I_6=2(\sqrt6-\sqrt5),\\
 I_m&=2(2\sqrt m-\sqrt{m-1}-\sqrt{m+1})\qquad(3\le m\le5).
\end{align*}
With $\rho<0.608$ we have
\[
 \sqrt2\rho+\sum_{m=2}^6I_m\bar G_m
 \le\sqrt2\cdot0.608+\sum_{m=2}^6I_m(c_m+0.924d_m)/36<2.188 .
\]
These numerical inequalities are also checked in
\texttt{profile.py}. Adding the errors gives
$A(T)<2.188+3/\sqrt T+264/T<2.1915$.
This proves~\eqref{eq:large} and completes the extremum
calculation.

%% file: constant.tex
\section{Computing the typical constant}\label{sec:constant}

For the prime squares $g(m)=\E\min(1,\card{S_m}/2)$.
The integration by parts in Section~\ref{sec:limit} gives
\[
 \frac{c_*}{2}=\sum_{m\ge1}w_m(g(m)-g(m-1)),\qquad
               w_m=2(\sqrt m-\sqrt{m-1}).
\]
The weights decrease, and the increments are nonnegative
by using one realization for all lengths. To avoid subtracting near-equal
numbers in the tail, sum by parts once more to obtain
\[
 \frac{c_*}{2}=\sum_{m=1}^M (w_m-w_{m+1})g(m)+R_M,
   \qquad w_{M+1}g(M)\le R_M\le w_{M+1}.
\]
Indeed the weights $w_m-w_{m+1}$ beyond $M$ sum to
$w_{M+1}$.

We describe the finite check in \texttt{constant.py}.
For $M=48$, first sieve by $4,9,25$. The $900$ possible
starts over a period give the distributions of the survivor
counts for every $m\le M$. Each later modulus $b=p^2$
exceeds $M$. With $j$ remaining sites its action on the
expectation of a function $F$ of the count is
\[
          (T_bF)(j)=(1-j/b)F(j)+(j/b)F(j-1)
\]
for $j\ge1$, with no change at zero. We therefore need no
further information about the positions.

For $p>P=10^6$ replace the single forbidden class by
independent deletions of the current sites, with probability
$p^{-2}$ each. For $j\ge1$ positions the total variation
distance for one prime is exactly
\[
 \frac{j}{p^2}\big(1-(1-1/p^2)^{j-1}\big)
               \le j(j-1)/p^4.
\]
Indeed the original law has excess mass precisely on
singleton deletions when $j>1$, and is identical when
$j=1$. By coupling successively the total error for a
function in $[0,1]$ is at most $j(j-1)/(3P^3)$,
using the initial $j$. The independent survival
probability in this tail is
\[
                z=\frac{6/\pi^2}{\prod_{p\le P}(1-p^{-2})}.
\]
For $j\ge1$ the expected value of the capped function
under this replacement is
$1-(1-z)^j-(j/2)z(1-z)^{j-1}$. It increases weakly with
$z$ by binomial coupling. Enlarge this interval by the
coupling error at both ends and intersect with $[0,1]$.
Start with zero for $j=0$. Apply the $T_b$ in descending
order of primes from $P$ down to $7$, then average with
the initial distributions modulo $900$.

The calculation encloses $\pi$ using
$16\arctan(1/5)-4\arctan(1/239)$ and consecutive partial
sums of the alternating series. It rounds products and
transitions outwards at scale $10^{40}$ and uses integer
square roots as in Section~\ref{sec:extrema}. For
$w_m-w_{m+1}$ the error from using the three lower
approximations to the roots is at most $4\cdot10^{-40}$.
For example $g(1)=3/\pi^2$, $g(2)=6/\pi^2$ and
$0.99999946<g(10)<0.99999947$. The resulting bounds are
\[
  2.182110138512359016\le c_*\le 2.182110138512359122 .
\]
The program also checks compatibility with a shorter
calculation using $M=24$, period $36$ and $P=10003$.
This proves the remaining assertion of Theorem~\ref{th:main}.

\subsect{Reproduction and scope}
The Zenodo deposit includes the three supplementary files.
Run \texttt{python3 profile.py} and \texttt{python3 constant.py}
with assertions enabled. Both supplementary files use
arbitrary-precision integers and rationals from the Python
standard library. On one Linux run with Python 3.12 the
two commands together took under seven seconds, with peak
resident memory below $40$ MiB. The computations check the
finite numerical inequalities. The asymptotic arguments
are given in the text.

The supplement \texttt{BlockCosts.lean} proves the finite
version of the list estimate~\eqref{eq:list} in Lean 4.35.0.
In \texttt{BlockCosts.sieve\_tail}, take the candidate set
to be all residues except $A_b$ with $k$ sites still
present before step $b$. Distinct classes have disjoint sites. Labelling
sites by candidate and position therefore gives the required
injection.
Translate the window to $[0,n)$, take $B=b$, and retain any
finite nonempty set of later moduli. Then $n\le KB$ and the
later moduli exceed both $B$ and $K$ for large $n$.
The file also proves the two finite coding tail comparisons
in denominator-free form (\texttt{encoder} and \texttt{decoder}).
It specifies the Mathlib revision and the replay command.

The input on signs is Vojdanovski's theorem with Codex
\cite{V}. Its written proof uses the Dirichlet case of
\cite[Corollary~1.2]{OAI}. An earlier check of the affine
input in Lean used the compact formalization of GRH
from the work of Alp\"oge with Claude \cite{Alpoge},
as described in \cite[closing note]{Orbits}.

OpenAI Codex (GPT-6) provided substantial assistance with
research, proofs, literature searches, calculation, writing,
internal review and preparation of files. No part is claimed
to have been verified and understood by a human.